\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,array,enumitem}

\usepackage{microtype,xcolor,fancyhdr,titlesec,needspace,tikz,xurl}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{HTML}{192F46}
\definecolor{sea}{HTML}{005D60}
\definecolor{rust}{HTML}{9A431D}
\definecolor{wash}{HTML}{EFF6F4}
\definecolor{line}{HTML}{B7CACD}
\usepackage[unicode,colorlinks=true,citecolor=sea,urlcolor=sea,linkcolor=sea,
  pdfauthor={Kazuki Matoya},
  pdftitle={A Deterministic Algorithm for Edmonds' Problem with Coefficients of Rank at Most Two},
  pdfsubject={Commutative symbolic rank over an arbitrary field},
  pdfkeywords={Edmonds' problem, symbolic rank, polynomial identity testing, matrix completion, Lean 4},
  pdfdisplaydoctitle=true]{hyperref}
\usepackage{bookmark}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=*}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\ad}{\operatorname{adj}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\e}{e_1}
\newcommand{\g}{e_2^{\mathsf T}}

\newcommand{\leanfile}[1]{\href{https://github.com/tomabou/math/blob/c3d168765d78454c491ab5cd581886c3f1e038ca/edmonds-2r/lean/#1.lean}{\texttt{#1.lean}}}

\newcommand{\MSTitle}{A Deterministic Algorithm for Edmonds' Problem with Coefficients of Rank at Most Two}
\newcommand{\MSPaperTitle}{A Deterministic Algorithm for Edmonds' Problem with Coefficients of Rank at Most Two}
\newcommand{\MSDisplayTitle}{A Deterministic Algorithm for Edmonds' Problem\\with Coefficients of Rank at Most Two}
\newcommand{\MSShortTitle}{Edmonds' Problem with Coefficient Rank at Most Two}
\newcommand{\MSRecord}{Hexagon 2612.09001}
\newcommand{\MSRecordLink}{https://hexagonmath.org/2612.09001}
\newcommand{\MSBeforeDate}{Revision of \href{https://hexagonmath.org/2612.09001v3}{v3}\enspace\textperiodcentered\enspace }
\newcommand{\MSDate}{1 January 2027}
\newcommand{\MSMain}{thm:main}
\newcommand{\MSProofSection}{sec:formal}
\newcommand{\MSProofURL}{https://github.com/tomabou/math/tree/c3d168765d78454c491ab5cd581886c3f1e038ca/edmonds-2r}
\newcommand{\MSProofID}{c3d168765d78}
\newcommand{\MSDeclaration}{SymbolicRank.edmonds\_rank\_two}
\newcommand{\MSProofFile}{https://github.com/tomabou/math/blob/c3d168765d78454c491ab5cd581886c3f1e038ca/edmonds-2r/lean/Edmonds.lean\#L75}
\newcommand{\MSTextWidth}{158mm}

\RequirePackage{geometry,xcolor,fancyhdr,titlesec,hyperref,etoolbox}
\providecommand{\MSTextWidth}{158mm}
\providecommand{\MSAuthor}{Kazuki Matoya}
\providecommand{\MSOrcid}{0009-0003-6714-827X}
\providecommand{\MSAuthorPage}{https://github.com/tomabou}
\providecommand{\MSDisplayTitle}{\MSTitle}
\providecommand{\MSPaperTitle}{\MSTitle}
\providecommand{\MSDate}{\today}
\providecommand{\MSRecord}{Preprint}
\providecommand{\MSRecordLink}{}
\providecommand{\MSBeforeDate}{}
\providecommand{\MSMain}{thm:main}
\providecommand{\MSProofSection}{sec:verification}
\providecommand{\MSProofURL}{}
\providecommand{\MSProofID}{}
\providecommand{\MSProofFile}{}
\providecommand{\MSDeclaration}{}
\providecommand{\MSProofHeading}{Formal verification}
\providecommand{\MSShortTitle}{\MSTitle}
\providecommand{\MSIfLink}[2]{\ifdefempty{#1}{#2}{\href{#1}{#2}}}
\definecolor{MSInk}{HTML}{15364A}
\definecolor{MSAccent}{HTML}{00635E}
\definecolor{MSSlate}{HTML}{41576A}
\definecolor{MSRule}{HTML}{A0BABB}
\title{\MSTitle}
\author{\MSAuthor}
\date{\MSDate}
\hypersetup{pdfauthor={\MSAuthor},pdftitle={\MSPaperTitle},pdflang={en},
  pdfdisplaydoctitle=true,colorlinks=true,linkcolor=MSAccent,
  citecolor=MSAccent,urlcolor=MSAccent,bookmarksnumbered=true}
\newcommand{\MSRoman}{\fontfamily{lmr}\selectfont}
\newcommand{\MSSans}{\fontfamily{lmss}\selectfont}
\newcommand{\MSPageNumber}{{\small\MSSans\color{MSInk}\thepage}}
\fancypagestyle{msopening}{\fancyhf{}\fancyfoot[C]{\MSPageNumber}%
 }
\titleformat{\section}{\normalfont\MSRoman\bfseries\fontsize{14}{17}\selectfont\color{MSInk}}%
  {\textcolor{MSAccent}{\thesection}}{.68em}{}
\titleformat{\subsection}{\normalfont\MSRoman\bfseries\fontsize{12}{15}\selectfont\color{MSInk}}%
  {\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .9ex minus .3ex}{1.25ex plus .25ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.85ex plus .25ex}
\newcommand{\MSRuleLine}[2]{\par\nobreak\nointerlineskip
  \hbox{\color{#1}\rule{\linewidth}{#2}}\par\nobreak}
\renewcommand{\maketitle}{%
  \thispagestyle{msopening}\pdfbookmark[1]{Title and abstract}{msopening}%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  {\MSSans\small\color{MSSlate}\MSIfLink{\MSRecordLink}{\textbf{\MSRecord}}%
     \hfill\MSBeforeDate\MSDate\par}
  \vspace{6pt}\MSRuleLine{MSAccent}{.85pt}\vspace{10pt}%
  {\MSRoman\bfseries\fontsize{18}{21.6}\selectfont\color{MSInk}%
    \raggedright\MSDisplayTitle\par}
  \vspace{7pt}%
  {\MSRoman\large\color{MSInk}\MSAuthor
    \hfill{\MSSans\footnotesize\href{https://orcid.org/\MSOrcid}{ORCID \MSOrcid}%
    \hspace{1.2em}\href{\MSAuthorPage}{Contact}}\par}
  \vspace{8pt}\MSRuleLine{MSRule}{.45pt}\vspace{7pt}%
  \endgroup}
\renewenvironment{abstract}{\par\begingroup\small\setlength{\parindent}{0pt}%
  \setlength{\parskip}{2.5pt}\textbf{\color{MSInk}Abstract.}\enspace\ignorespaces}%
  {\par\endgroup\nobreak\vspace{6pt}}
\newcommand{\MSGuide}[1]{%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  \MSRuleLine{MSRule}{.45pt}\vspace{6pt}%
  {\MSSans\small\bfseries\hyperref[\MSMain]{Theorem~\ref*{\MSMain}}%
   \hspace{1.3em}\hyperref[\MSProofSection]{\MSProofHeading}%
   \ifdefempty{\MSProofURL}{}{\hfill\href{\MSProofURL}{Proof sources \texttt{\MSProofID}}}\par}
  \ifdefempty{\MSProofFile}{}{%
   \vspace{2pt}{\small\color{MSSlate}\MSSans Lean 4\enspace
      \href{\MSProofFile}{\texttt{\MSDeclaration}}\par}%
  }%
  \vspace{2pt}{\small\color{MSSlate}\raggedright #1\par}%
  \vspace{6pt}\MSRuleLine{MSRule}{.45pt}\endgroup}

\begin{document}
\maketitle
\begin{abstract}
Each entry of a square matrix is a constant or a variable, and no variable appears more than twice. Is the determinant the zero polynomial? We give a deterministic polynomial-time test over every field, resolving a question posed by Aravind and Joglekar in 2015. We also compute the commutative rank of a rectangular affine matrix, the size of its largest square submatrix with a nonzero determinant polynomial. Ivanyos, Karpinski and Saxena allowed each variable's coefficient matrix to have rank at most one. We allow rank two and return a witnessing minor and an assignment making it nonzero, over an extension field if needed. Tracking cancellations in a Schur complement lets us measure progress even when the rank stays fixed. Lean 4 verifies correctness and polynomial instruction bounds.
\end{abstract}
\MSGuide{Section~\ref{sec:overview} illustrates the search, and Sections~\ref{sec:formal} and~\ref{sec:code} separate the formal guarantees from the Python examples.}

\section{Introduction}\label{sec:intro}
In 1967 Edmonds asked for a good algorithm to compute the rank of a
matrix whose entries are \textquotedblleft zeros and indeterminates not necessarily
distinct\textquotedblright{} \cite[p.~244]{edmonds}. The last three words matter. With
a different indeterminate in each occupied position, the rank is the
maximum size of a matching between rows and columns. Each perfect
matching in a square submatrix contributes a different monomial to
its determinant. Repeating a symbol allows two such terms to cancel.
In the matrix with both rows equal to $(x,y)$, the two matchings
contribute $xy$ and $-yx$.

What if each symbol can occur twice? Aravind and Joglekar
\cite[\S5]{aj} recorded the determinant identity test for this case as
open in 2015. We solve it in a form invariant under changes of row
and column bases.

Let $\F$ be a field, let $x_1,\ldots,x_m$ be independent commuting
indeterminates, and put
\begin{equation}\label{eq:pencil}
 A(x)=A_0+\sum_{i=1}^{m} x_i A_i,\qquad A_i\in\F^{n\times p}.
\end{equation}
Given the matrices explicitly, we seek the \emph{commutative rank}
$r_*=\rk_{\F(x_1,\ldots,x_m)} A(x)$.

\begin{theorem}\label{thm:main}
Suppose $\rk A_i\le 2$ for $1\le i\le m$. Set $N=m+n+p+1$ and
\[
 \mathcal W=N^4+np(1+\min(n,p))(m+1)^{11}.
\]
A deterministic algorithm computes $r_*$, row and column indices of
a minor of order $r_*$, and a point where that minor is nonzero.
With $32(m+2)^3$ distinct field elements supplied, it uses
$O(\mathcal W)$ instructions, hence $O(N^{14})$. The output point
uses only the first three elements. Over $\Q$ it constructs its grid
within the same bound and returns a point in $\{0,1,2\}^m$.

Without a grid, $O(\mathcal W N^{141})$ base-field instructions
suffice, hence $O(N^{155})$, with a witness in $\{1,u,u^2\}^m$ for one
indeterminate $u$. For dense inputs the bit complexity over $\Q$ and
explicit finite fields with efficient arithmetic is polynomial.
\end{theorem}
The bounds include zero tests, index arithmetic and single-cell array
operations (Section~\ref{sec:complexity}). They allow arbitrary $A_0$ and
all characteristics. When $n=p$, the test $r_*=n$ decides whether
$\det A(x)$ is a nonzero polynomial.

\paragraph{Which algorithm to use.}
Here one can follow a rank increase through a small interaction graph
and run the examples in Section~\ref{sec:code}. For a faster asymptotic
bound with the same outputs, the later algorithm
in~\cite[Theorem~1.1]{matoyaFast} takes
$O_\varepsilon(N^{2.995+\varepsilon})$ operations on inputs given as
$A_i=U_iV_i$ with inner dimension two. Starting from the explicit
matrices of Theorem~\ref{thm:main} adds $O((1+m)np+N)$ for reading and
factoring, which can be cubic. A separate result~\cite[Theorem~1]{matoyaBounded}
computes the rank for any fixed coefficient rank bound $d$, with a
polynomial that depends on $d$. Section~\ref{sec:limits} illustrates
why our local argument does not directly extend to $d=3$.

\subsection{From rank-two coefficients to read-twice determinants}\label{sec:occurrences}
Call a matrix \emph{read-twice} if its entries are field elements or
indeterminates and each indeterminate occurs in at most two positions.
Its variable coefficients have rank at most two. Conversely, even a
dense pencil satisfying Theorem~\ref{thm:main} admits a read-twice
representation after adding rows and columns. The determinant
conversion is due to Anderson, Shpilka and Volk, as recorded by
Ikenmeyer and Landsberg \cite[Rem.~2.10]{il}. We give the rank
identity using the block construction in Soma \cite[\S3.1]{soma}.

Factor $A_i=U_iV_i$ through $d_i=\rk A_i$ coordinates. Discard zero
terms, concatenate the $U_i$ horizontally into $U$ and the $V_i$
vertically into $V$, and put
\[
 d=\sum_i d_i\le 2m,\qquad X=\bigoplus_i x_i I_{d_i},
 \qquad A(x)=A_0+UXV .
\]
Use one copy of $x_i$ for each of its $d_i$ coordinates. Then
\begin{equation}\label{eq:twice}
 D(x)=\begin{pmatrix}
 I_d&0&V\\ X&I_d&0\\ 0&U&A_0
 \end{pmatrix},
 \qquad \rk D(x)=2d+\rk A(x).
\end{equation}
Indeed, the leading $2d\times 2d$ block has determinant one and its
inverse replaces $X$ by $-X$. The resulting Schur complement is
$A_0+UXV$. Hence $D$ is read-twice and, in the square case,
$\det D(x)=\det A(x)$. The construction adds at most $4m$ rows and
columns and works even when some $x_i$ are zero.

Even an identity test for square read-twice determinants would suffice
to compute the rank of $D$. Starting with the empty minor, extend a
nonzero minor by one row and one column whenever possible. A nonzero
entry of its Schur complement would give such an extension, so this
process stops exactly at the symbolic rank.

\subsection{When does a maximizing assignment exist in the base field?}
In 2006 Harvey, Karger and Yekhanin
\cite[Fig.~1]{hky} charted the complexity of matrix completion by field
size and number of occurrences. Their chart left open, for example,
the case of two occurrences over the three-element field. They proved
that deciding whether a read-twice matrix has a nonsingular completion
over $\F_2$ is NP-complete \cite[Cor.~3, 10]{hky}. Theorem~\ref{thm:main}
gives a sharp boundary for two occurrences.

\begin{corollary}\label{cor:completion}
Over any explicitly represented finite field with efficient arithmetic
and at least three elements, maximum-rank completion of read-twice
matrices is in deterministic polynomial time. The assignment may use
any prescribed set of three distinct field elements.
\end{corollary}
\begin{proof}
Take the minor returned by Theorem~\ref{thm:main}. In its determinant
each variable has degree at most two. Holding all other coordinates
fixed, try the three prescribed values and keep one for which the
determinant stays nonzero. At most $3m$ evaluations yield a base-field
assignment of rank $r_*$. Every larger minor vanishes
identically, so no assignment can have larger rank.
\end{proof}
Over $\F_2$ the read-twice matrix
$[x]\oplus\left(\begin{smallmatrix}x&1\\1&1\end{smallmatrix}\right)$
has determinant $x(x-1)$, hence rank three over $\F_2(x)$. Both
base-field evaluations have rank two. Section~\ref{sec:complexity}
explains how to obtain a witness over a small extension.

\subsection{Earlier algorithms and the obstruction at rank two}\label{sec:prior}
The general deterministic problem has a history of nearly six decades.
Random specialization has been available since the work of
Lov\'asz \cite{lov79} and the polynomial identity tests of
Zippel and Schwartz \cite{zippel,schwartz}. A nonzero minor of order $r_*$
has total degree at most $r_*$. Independent uniform
sampling from a set of size $s$ misses that minor with probability at
most $r_*/s$. The difficulty is to find a good point deterministically
without knowing which minor to preserve. The algorithm here makes
adaptive choices using the given coefficient matrices.

\paragraph{Rank one.}
For $A_0=0$ and $A_i=u_i v_i^{\mathsf T}$, let $U$ have columns $u_i$
and $V$ have rows $v_i^{\mathsf T}$. For $|I|=|J|=k$, Cauchy--Binet gives
\[
 \det A[I,J]=\sum_{|S|=k}\det U[I,S]\det V[S,J]\prod_{i\in S}x_i .
\]
Distinct index sets contribute distinct monomials.
Maximizing $k$ amounts to finding a largest set independent in both
vector families. This is linear matroid intersection \cite{lov89}.
Ivanyos, Karpinski and Saxena \cite[Thm.~1.1]{iks} allowed an
arbitrary constant matrix.

\paragraph{Two summands with one variable.}
A rank-two coefficient is a sum of two rank-one matrices. Giving
each summand its own indeterminate can change the answer. For example,
\[
 T(x,y,z)=\begin{pmatrix}0&x&y\\-x&0&z\\-y&-z&0\end{pmatrix}
 \quad\text{has rank }2,\qquad
 \det\begin{pmatrix}0&x&y\\-x'&0&z\\-y&-z&0\end{pmatrix}
 =(x'-x)yz .
\]
Setting $x'=x$ cancels the two terms in every characteristic.

Two important settings impose further structure. If $A_0=0$ and
$A_i=u_i v_i^{\mathsf T}-v_i u_i^{\mathsf T}$, the rank is twice
the maximum number of pairs $(u_i,v_i)$ whose vectors are jointly
independent. This is linear matroid parity \cite{lov80,lov89}. Soma \cite{soma}
treated the case with an alternating constant. Pak \cite{pak} recently
gave an elementary algorithm using $O(mn^3)$ arithmetic operations
and comparisons over $\Q$ for that case. A different class
assigns a distinct variable to each block of a partition into
$2\times2$ blocks. Iwata and Murota \cite{im} established a min--max theorem
there, and Hirai and Iwamasa \cite{hi} gave a combinatorial algorithm.
Theorem~\ref{thm:main} allows both kinds of structure to be absent.

\paragraph{Why noncommutative rank does not suffice.}
Deterministic algorithms for noncommutative rank \cite{ggow,iqs}
compute an upper bound on $r_*$. For rank-two coefficients Iwamasa
\cite[Thm.~1.1]{iwamasa} proved that the generic second blow-up of
the homogenized pencil attains that bound after division by two. For $T$ above, substitute the $2\times2$
matrices $I,E_{12},E_{21}$ for $x,y,z$, where $E_{ij}$ are matrix
units. The resulting $6\times6$ matrix is nonsingular since eliminating
the first two block rows leaves
$E_{21}E_{12}-E_{12}E_{21}=\diag(-1,1)$. Thus the normalized rank
is three, whereas the commutative rank of $T$ is two.

\paragraph{Progress at fixed rank.}
Geelen's matching algorithm \cite{geelen} and Pak's bordered matrices
\cite{pak} illustrate how a change can improve an auxiliary quantity
while preserving rank. We count ordered terms in a Schur complement
expansion. Even if the coefficient of $x_i x_j$ vanishes, the two orders
$i,j$ and $j,i$ may each contribute a nonzero term.
Section~\ref{sec:overview} explains how to use this cancellation.

\section{How to make progress when the rank stays fixed}\label{sec:overview}

Suppose we have found a point $t$ at which $A(t)$ has rank $r$.
A nonzero minor of order $r$ certifies the lower bound. How can we tell
whether any larger minor survives? One would like to change a few
coordinates of $t$ and try again. Even when every variable has coefficient
rank two, every point of higher rank may differ from $t$ in \emph{all}
coordinates. We will track a second quantity that small changes can
increase while we keep the same pivot.

\subsection{A single entry after elimination}
With the notation of Section~\ref{sec:occurrences}, the perturbation at $t$ is $A(t+x)-A(t)=UXV$. Thus $x_i$ acts
by the same scalar on both coordinates when $d_i=2$. Eliminate the
rows and columns of an invertible pivot of order $r$. Each entry of
the Schur complement is a \emph{scalar transfer} of the form
\[
 h(x)=aX(I-CX)^{-1}b
 =\sum_i x_i a_i b_i+\sum_{i,j}x_i x_j\,a_i C_{ij} b_j+\cdots .
\]
Here $a_i,b_i$ are a row and a column of length $d_i$, respectively,
and $C_{ij}$ maps block $j$ to block $i$. We use the series at zero to
explain the algorithm. Computing its higher terms is unnecessary. We call a
point $x$ \emph{regular} if $\det(I-CX)\ne0$, so the pivot stays invertible.
A nonzero value of one such $h$ at a regular point raises the rank.
If all these functions vanish identically, $r$ is the answer.
Section~\ref{sec:reduction} proves this reduction.

\subsection{Keeping track of the terms that cancel}
For distinct $i,j$ the coefficient of $x_i x_j$ is
$H_{ij}+H_{ji}$, where $H_{ij}=a_i C_{ij} b_j$. The sum can vanish
even if both terms are nonzero. Record each nonzero ordered term as an \emph{interaction}. Once the tests on pairs vanish, $H_{ij}=-H_{ji}$,
so we may draw a single edge $ij$ for the two interactions. The graph
retains information that is lost in the coefficients of the commutative
power series.

Call the rows $a_i$ and columns $b_i$ the \emph{terminals}. First suppose
they are all nonzero, so the system is \emph{active}. Work over a field
with the grid in Theorem~\ref{thm:main}. Repeat the following search.
\begin{enumerate}[leftmargin=1.65em,label=\arabic*.]
\item \textbf{Test the scalar.} Set all but at most five variables to zero
and test each resulting restriction. If a restriction of $h$ is nonzero, find a regular
point witnessing it, raise the rank and choose a new pivot.
\item \textbf{Grow the graph.} Look for a change on at most three
coordinates that exposes a missing interaction $H_{ij}$ between two
other vertices. The new point must be regular, all old interactions must
survive, and all blocks must remain active. If successful, move to that
point and repeat.
\item \textbf{Stop.} If both searches fail, $h$ vanishes identically by
Theorem~\ref{thm:alternative}. Continue with the next residual entry.
\end{enumerate}
Step 2 changes the origin locally for this entry. Since step 1 failed,
the move $z$ satisfies $h(z)=0$. We expand around $z$ by replacing
$a,b,C$ with
\[
 a'=a(I-ZC)^{-1},\qquad b'=(I-CZ)^{-1}b,\qquad
 C'=(I-CZ)^{-1}C,\qquad Z=X(z).
\]
In particular, $h(z+x)=a'X(I-C'X)^{-1}b'$ and the new interactions
are $H'_{ij}=a'_i C'_{ij} b'_j$. A newly exposed interaction can still
cancel with its reverse. Its purpose is to measure progress. Each move
adds a directed interaction and there are at most $m(m-1)$ of them.
If a later test succeeds at $y$, the point $t+\sum z+y$ has rank
greater than $r$.

\subsection{Two moves in a seven-variable example}\label{sec:walk}
Work over $\Q$. In every block take $b_i=e_1$ and $a_i=e_2^{\mathsf T}$.
With $E_{pq}$ denoting a $2\times 2$ matrix unit, the nonzero blocks are
\[
 C_{12}=-C_{21}=E_{21},\qquad C_{77}=E_{12},\qquad
 C_{k,k+1}=E_{11},\quad C_{k+1,k}=E_{22}\quad(2\le k\le6).
\]
Use $X=\bigoplus_{i=1}^7 x_i I_2$ and form the $15\times15$ pencil
\[
 B(x)=\begin{pmatrix}I-CX&b\\-aX&0\end{pmatrix}.
\]
Each variable occurs in two columns. To compute $\det B(x)$, write the
$i$th block of $w=X(I-CX)^{-1}b$ as $(s_i,y_i)^{\mathsf T}$.
We can solve $w=X(b+Cw)$ in the following order.
\begin{align*}
 s_1&=x_1, & y_2&=-x_1x_2, & y_k&=x_k y_{k-1}\quad(3\le k\le7),\\
 s_7&=x_7(1+y_7), & s_k&=x_k(1+s_{k+1})\quad(6\ge k\ge2),
 & y_1&=x_1s_2.
\end{align*}
The same ordering makes $I-XC$ and $I-CX$ unit triangular. With $p_k=x_1\cdots x_k$ we get
$y_k=-p_k$ for $k\ge2$ and $y_1=\sum_{k=2}^7 p_k+p_7y_7$. Hence
\[
 \det B(x)=h(x)=\sum_{i=1}^7 y_i=-p_7^2.
\]
The initial rank is 14. Fixing even one coordinate at zero keeps it there.

For one possible sequence of moves, shift the origin to $z=(0,u,v,0,0,0,0)$. Since $(CZ)^3=0$,
we have $C'=C+CZC+CZCZC$. Its first block row has just three
potentially nonzero blocks,
\[
 C'_{12}=E_{21},\qquad C'_{13}=C_{12}uC_{23}=uE_{21},\qquad
 C'_{14}=C_{12}uC_{23}vC_{34}=uvE_{21}.
\]
Also $a'_1=(-u(1+v),1)$, $b'_2=(1+v)e_1$ and $b'_k=e_1$ for $k\ge3$.
On indices $2,\dots,7$, all blocks remain upper triangular and the
output rows are multiples of $e_2^{\mathsf T}$. Every two-variable test
still vanishes, so the reverse interactions have opposite signs.
The only possible edges have weights
\[
 H'_{12}=1+v,\qquad H'_{13}=u,\qquad H'_{14}=uv .
\]
\begin{center}
\begin{tikzpicture}[x=.95cm,y=.95cm,
  site/.style={circle,inner sep=0pt,minimum size=16pt,draw=ink,
    line width=.55pt,fill=white,text=ink,font=\footnotesize},
  old/.style={draw=ink,line width=.95pt},
  added/.style={draw=sea,line width=1.5pt}]
\foreach \loc/\panel/\minimum/\point in
 {0/0/7/{(0,0)},5.25/1/6/{(1,0)},10.5/2/5/{(1,1)}} {
 \begin{scope}[shift={(\loc,0)}]
  \coordinate (hub) at (0,0);
  \foreach \k in {2,...,7} {
   \coordinate (p\k) at ({210-60*(\k-2)}:1.22);
  }
  \draw[old] (hub)--(p2);
  \ifnum\panel=1 \draw[added] (hub)--(p3);\fi
  \ifnum\panel=2
      \draw[old] (hub)--(p3);
      \draw[added] (hub)--(p4);
  \fi
  \node[site] at (hub) {1};
  \foreach \k in {2,...,7} {
    \node[site] at (p\k) {\k};
  }
  \ifnum\panel>0 \node[site,fill=ink,text=white] at (p2) {2};\fi
  \ifnum\panel>1 \node[site,fill=ink,text=white] at (p3) {3};\fi
  \node[font=\small] at (0,1.87) {$(u,v)=\point$};
  \node[font=\small] at (0,-1.87) {$\minimum$ changes needed};
 \end{scope}}
\foreach \xx in {1.85,7.10}{
 \draw[-{Stealth[length=2mm]},line width=.75pt,draw=ink] (\xx,0) -- ++(1.55,0);
}
\end{tikzpicture}

{\small\textbf{Figure 1.} Filled vertices have value one. The labels below
the graphs count the remaining coordinate changes needed for rank 15.}
\end{center}
After setting $x_2=1$ and then $x_3=1$, the five coordinates
$\{1,4,5,6,7\}$ suffice. Setting them to one gives determinant $-1$.
The second move illustrates a precaution. Taking $v=-1$ would also
expose $\{1,4\}$, but would erase $\{1,2\}$ and deactivate block 2.

\subsection{Why do five variables and three coordinates suffice?}
The example suggests trying to predict which coordinates a witness
will use. That set can be large, and even a prescribed missing edge can
require arbitrarily many coordinates to appear (Section~\ref{sec:limits}).
When a nonzero scalar escapes the five-variable test, must \emph{some}
missing edge be easy to expose? Two choices, made in order, give the
bounds.

\paragraph{First minimize a scalar restriction.}
Suppose the scalar test fails although $h\ne0$. Choose an
inclusion-minimal set $S$ on which the restriction is nonzero. Then
$|S|\ge6$. Leave three of its variables free, treating the other variables
of $S$ as indeterminates in the coefficient field. The resulting transfer
on three vertices is nonzero, yet it vanishes on every pair. Its graph
can be neither empty nor complete by Lemma~\ref{lem:triple}. The empty
case follows from upper triangularity. In the complete case, the
two-variable identities force the two blocks on each edge to be
adjugates in suitable coordinates, which makes the entire scalar cancel.

Since a nonzero interaction persists under formal elimination, no
original triple in $S$ forms a triangle. A triangle-free graph on at
least six vertices contains an independent triple by $R(3,3)=6$.
Leave this triple free. Its graph must acquire an edge. This explains
the cutoff of five and gives an initial bound of $|S|-3$ on the number of
coordinates needed to expose \emph{some} edge.

\paragraph{Then minimize the number of coordinates exposing any edge.}
Choose a smallest exposing set $W$ over all missing pairs $ij$ in $S$.
The bound just proved makes $W\cup\{i,j\}$ a proper subset of $S$,
so the scalar vanishes on it. Minimality of $W$ keeps the graph on
remaining vertices unchanged after any smaller elimination inside $S$.
Each vertex of $W$ must be adjacent to $i$, to $j$, or to both. A vertex
adjacent to neither would leave three pairwise nonadjacent vertices just
before its own elimination if we saved it for last. The upper triangular
blocks on that triple could expose no edge. Two vertices of the same
type share a neighbor and hence are nonadjacent.
Lemma~\ref{lem:independent} rules out such a pair by eliminating all the
other vertices of $W$ first. Its key fact is specific to dimension two.
If $a_i b_i=0$ and $a_i,b_i$ are nonzero, then $\ker a_i$ is precisely the
line spanned by $b_i$. This turns a zero interaction into a dependence
of two columns. At most one vertex of each type remains, giving $|W|\le3$.

\subsection{From the proof to a finite search}
The algorithm never constructs $S$. It tries supports of size at most
five. Three values per variable detect a nonzero numerator, possibly
at a pole. A line through that point finds a regular witness.
Nine values detect a new interaction at a regular point. A second
line search preserves the old interactions. The verified program
simplifies both local tests by using 42 values and checking regularity
directly (Sections~\ref{sec:algorithm} and~\ref{sec:complexity}).

There are $O((m+1)^5)$ constant-size scalar tests. Trying all triples
and ordered pairs has the same cost. With at most $m(m-1)$ changes,
this gives $O((m+1)^7)$ instructions per active transfer.

What if a terminal vanishes? First keep only blocks with nonzero
inputs, then only those with nonzero outputs among the survivors.
When a restricted scalar vanishes, ask whether moving on these blocks
can activate another terminal. Each coordinate of that terminal is again
a scalar transfer. If none can be activated, elimination certifies that
the full scalar vanishes (Section~\ref{sec:activation}).

Each of these two levels makes $O((m+1)^2)$ calls to the next.
This gives $O((m+1)^{11})$ per entry. We test at most $np$ entries
on each of at most $1+\min(n,p)$ passes, including the final one.

\linespread{1.05}\selectfont
\section{From rank augmentation to a scalar transfer}\label{sec:reduction}
Keep the factorization from Section~\ref{sec:occurrences}. We work directly
with $A(x)=A_0+UXV$ in its original dimensions. For a block of size
$d_i\in\{1,2\}$, $X=X(x)$ acts by $x_i I_{d_i}$. Write
$d=\sum_i d_i$ and $[m]=\{1,\ldots,m\}$.

Take a numeric base point $t$ and a pivot $P=M[I,J]$ of order
$r=\rk M$ in $M=A(t)$. Start with $t=0$. Let
\[
 C=-V_{:,J}P^{-1}U_{I,:},\quad
 L=U-M_{:,J}P^{-1}U_{I,:},\quad
 R=V-V_{:,J}P^{-1}M_{I,:}.
\]
The empty pivot is allowed. The Schur complement of
$P+U_{I,:}XV_{:,J}$ in $A(t+x)$ equals the complementary rows and
columns of
\begin{equation}\label{eq:schur}
 L X(I-CX)^{-1}R .
\end{equation}
Indeed, first use constant row and column operations on $M$ to leave only
$P$ and zeros. The lower-right block of the update becomes
$L_{\bar I,:}X R_{:,\bar J}$. Eliminating the perturbed pivot gives
\eqref{eq:schur} by $(I+DE)^{-1}=I-D(I+ED)^{-1}E$.
The determinant of that pivot is $\det P\det(I-CX)$.

\subsection*{The task at one residual entry}
For a row $a$ of $L$ and a column $b$ of $R$, set
\begin{equation}\label{eq:h}
 h(x)=aX(I-CX)^{-1}b,\qquad
 v=X(I-CX)^{-1}b=X(b+Cv).
\end{equation}
All functions are regular at zero. We seek either an identity $h=0$, or
a point with $h\ne0$ and $\det(I-CX)\ne0$, called a \emph{regular witness}.
For a residual position $(i,j)$ the determinant on the pivot rows and
columns extended by $i,j$, with these indices last, is
\[
 \det P\cdot\det(I-CX)\,h(x).
\]
A regular witness therefore increases the numeric rank. Conversely, over
$\F(x)$ the perturbed pivot is invertible since its determinant is
nonzero at zero. If every residual entry is identically zero, block
elimination gives rank $r$ over that field. In particular, even a
specialization at which the pivot becomes singular cannot give higher
rank, since all larger minors vanish as polynomials. There are at most
$\min(n,p)$ increases.

\subsection*{Translation and restriction}
For a regular point $z$ let $Z=X(z)$ and define
\begin{equation}\label{eq:translate}
 b'=(I-CZ)^{-1}b,\qquad a'=a(I-ZC)^{-1},\qquad C'=(I-CZ)^{-1}C .
\end{equation}
The resolvent identity gives
\[
 h(z+x)=h(z)+a' X(I-C'X)^{-1}b',\qquad
 \det(I-C(Z+X))=\det(I-CZ)\det(I-C'X).
\]
Translations compose by addition. In particular, a witness in translated
coordinates lifts by addition whenever $h(z)=0$.

Write $h_S$ for setting variables outside $S$ to zero. Only the blocks in
$S$ are needed. To \emph{eliminate} a set $W$, translate by indeterminates
on $W$ and keep only the remaining blocks. This is an argument over a
rational function field. The algorithm uses numeric translations.

\section{The interaction graph}\label{sec:interaction}
A vertex $i$ is active on the input side if $b_i\ne0$ and active on the
output side if $a_i\ne0$. For now assume all vertices are active on both
sides. We remove this assumption in Section~\ref{sec:activation}. Define
\[
 H_{ij}=a_i C_{ij} b_j,\qquad H^W_{ij}=a_i^W C_{ij}^W b_j^W
 \quad(i,j\notin W).
\]
Superscript $W$ denotes elimination. Let $X_W$ be the block diagonal
matrix on $W$ and put $R_W=X_W(I-C_{WW}X_W)^{-1}$. Block
elimination in \eqref{eq:translate} gives
\begin{align}
 b_i^W&=b_i+C_{iW}R_W b_W,& a_i^W&=a_i+a_W R_W C_{Wi},\nonumber\\
 C_{ij}^W&=C_{ij}+C_{iW}R_W C_{Wj}.\label{eq:elim}
\end{align}
Setting the eliminated variables back to zero recovers the original blocks.
Thus a nonzero block or interaction persists under formal elimination.
A numeric choice of values could destroy it. This is why the algorithm
must check preservation when it chooses those values.

If all one- and two-variable restrictions of $h$ vanish, the coefficients
of $x_i,x_i^2,x_i x_j$ give
\begin{equation}\label{eq:jets}
 a_i b_i=0,\quad H_{ii}=0,\quad H_{ij}=-H_{ji}\quad(i\ne j).
\end{equation}
Consequently $d_i=2$. Draw the undirected edge $ij$ when $H_{ij}\ne0$.
In each block choose the first basis vector $b_i$ and a second vector on
which $a_i$ takes value one. Hence
\begin{equation}\label{eq:frame}
 b_i=\e,\qquad a_i=\g,\qquad
 C_{ij}=\begin{pmatrix}P_{ij}&Q_{ij}\\ H_{ij}&K_{ij}\end{pmatrix}.
\end{equation}
The symbols $P,Q,K$ in local arguments refer to these scalar arrays.

\subsection*{A normalization that preserves all relevant tests}
The proofs of the next two sections are simpler when a walk cannot
stay in the same block for two consecutive steps in the series for $h$.
We may arrange $C_{ii}=0$ simultaneously. First replace $C$ by $C+b f$
for a row $f$, with $f_i=(K_{ii}-P_{ii},-Q_{ii})$. Now $C_{ii}=K_{ii}I$.
Subtracting these scalar diagonal blocks amounts to the invertible changes
$x_i\mapsto x_i/(1-K_{ii}x_i)$ in the sense that the transfer with the
scalar blocks equals the transfer without them evaluated at the new variables.
Each change fixes zero.

For clarity, the feedback $C\mapsto C+bf$ divides $h$ by
$1-fX(I-CX)^{-1}b$. With $Z$ supported on $W$, set
$\beta=(1-fZ b')^{-1}$ and $g=f(I-ZC)^{-1}$. The new translated data are
\[
 b'_*=\beta b',\qquad a'_* =a'+\beta h(z)g,\qquad
 C'_* =C'+\beta b'g .
\]
These follow by the rank-one inverse formula. If $h_W=h_{W\cup\{i\}}=0$,
then $h(z)=0$ and $a'_i b'_i=0$. Hence for $i,j\notin W$ the new
$H_{ij}^W$ is $\beta H_{ij}^W$. Eliminating scalar diagonal blocks has
just the indicated change of variables on $W$ for off-diagonal $H_{ij}^W$.
This proves preservation in every use below. Basis changes within the
blocks preserve the quantities exactly.

\section{Eliminating all but three vertices}\label{sec:triple}
\begin{lemma}[Pair and triangle]\label{lem:triple}
Suppose all vertices are active on both sides and each restriction to at
most two vertices vanishes. In the frame \eqref{eq:frame} with
$C_{ii}=0$, every edge satisfies
\begin{equation}\label{eq:adj}
 C_{ji}=\ad(C_{ij}).
\end{equation}
If the graph is complete or has no edges, then $h=0$.
\end{lemma}
\begin{proof}
For an edge $ij$ write
\[
 C_{ij}=\begin{pmatrix}p&q\\u&t\end{pmatrix},\qquad
 C_{ji}=\begin{pmatrix}r&s\\-u&w\end{pmatrix},\qquad u\ne0 .
\]
In $h_{\{i,j\}}$ the respective coefficients of $x_i^2x_j$ and
$x_ix_j^2$ are $u(r-t)$ and $u(w-p)$ by expanding \eqref{eq:h}.
Thus $r=t,w=p$. The coefficient of $x_i^2x_j^2$ is now
$u^2(q+s)$, so $s=-q$, proving \eqref{eq:adj} in every characteristic.

If there are no edges, all $C_{ij}$ are upper triangular. Each block of
$v$ remains in $\F(x)\e$, and $h=0$. For a complete graph write
$v_i=(s_i,y_i)\T$. Since $v_i$ is proportional to $(b+Cv)_i$,
\[
 y_i=s_i(Hs+Ky)_i-y_i(Ps+Qy)_i.
\]
Summing gives
\[
 h=\sum_i y_i=s\T Hs+s\T(K-P\T)y-y\T Qy .
\]
Equation~\eqref{eq:adj} and the zero diagonal blocks make $H,Q$ alternating
and $K=P\T$. All three terms vanish.
\end{proof}

\begin{lemma}[Minimal nonzero scalar restriction]\label{lem:scalar}
Suppose $S$ is inclusion-minimal with $h_S\ne0$, $|S|\ge6$ and all
initial input and output blocks are nonzero. Then $H[S]$ has no triangle.
There exist a nonedge $ij$ of $H[S]$ and
$W\subseteq S\setminus\{i,j\}$ with $|W|\le |S|-3$ and $H_{ij}^W\ne0$.
\end{lemma}
\begin{proof}
Leave any three vertices $T\subset S$ and eliminate $S\setminus T$,
always restricting initially to $S$. The constant term is zero, the residual
transfer is nonzero, and every proper restriction of it is zero. Activity
persists. Lemma~\ref{lem:triple} forbids both a triangle and an empty graph
on the three remaining vertices. Original edges persist, so $H[S]$ is
triangle-free.

Every triangle-free graph on six vertices has three pairwise nonadjacent
vertices. Indeed, for one vertex, either three neighbors are independent
or three nonneighbors contain a nonadjacent pair. Leave such a triple
$T$ and eliminate the others. Some edge must appear, proving the claim
with $W=S\setminus T$.
\end{proof}

The order of the quantifiers matters. We now know that \emph{some}
missing interaction can be exposed without using all the vertices of
$S$ outside its two endpoints. We can therefore work inside a proper
restriction where the scalar is identically zero. The next lemma uses
that identity to shorten the exposing set.

\section{A local lemma for independent vertices}\label{sec:local}
The following lemma is applied after a first group of vertices has been
eliminated. All data in it can therefore be over a rational function field.
We ask whether a set $D$ of independent vertices can create an interaction
between two endpoints $i,j$ even though no member of $D$ does so by itself.
The second hypothesis below tests the same phenomenon in the other
direction by eliminating a common neighbor of two members of $D$.

\begin{lemma}\label{lem:independent}
Consider a transfer on $\{i,j\}\cup D$ with all blocks active and $h=0$.
Suppose $i,j$ are nonadjacent, $|D|\ge2$, $D$ is independent, every
$k\in D$ is adjacent to $j$, and either all or none of $D$ are adjacent
to $i$. Assume
\begin{align}
 H_{ij}^{\{k\}}&=0 &&(k\in D),\label{eq:first-test}\\
 H_{kl}^{\{j\}}&=0 &&(k,l\in D,\ k\ne l).\label{eq:second-test}
\end{align}
Then $H_{ij}^{D}=0$. The reverse interaction vanishes as well.
\end{lemma}
\begin{proof}
The normalization of Section~\ref{sec:interaction} applies since $h=0$
on this whole vertex set. Put $e=\e$ and $u=\g$.

\smallskip\noindent\textbf{One common endpoint.}
If $i$ is isolated,
$C_{ik}$ and $C_{ij}$ are upper triangular. The coefficient of $x_k$ in
$H_{ij}^{\{k\}}$ from \eqref{eq:elim} is
\[
 H_{ik}(P_{kj}-P_{ij})+H_{kj}(K_{ik}-K_{ij}).
\]
Consequently $K_{ik}=K_{ij}$ and $uC_{iD}=K_{ij}a_D$.
Because the $D$ blocks are upper triangular, $a_i^D$ is proportional to
$u$. Now $u C_{ij}^D=K_{ij} a_j^D$ by \eqref{eq:elim}, and
$a_j^D b_j^D=0$ gives the result.

\smallskip\noindent\textbf{Two common endpoints.}
Suppose both endpoints see every member of $D$. For this proof only,
write $M_k=C_{kj}$, and put
\[
 c_k=M_k e,\qquad \delta_k=\det M_k .
\]
Then $C_{jk}=\ad M_k$ by Lemma~\ref{lem:triple}, and $e,c_k$ form a
basis since $H_{kj}\ne0$. The key identity is
\begin{equation}\label{eq:key}
 C_{kl}c_l+M_k(\ad M_l)e=P_{kl}c_k+\delta_l e\qquad(k,l\in D).
\end{equation}
For $k=l$ it follows from $C_{kk}=0$. For $k\ne l$ eliminate $j$ at
$x_j=z$. The input at $k$ is $e+zc_k$, its output is a nonzero row
annihilating that vector, and the new block is
$C_{kl}+zM_k\ad M_l$. By \eqref{eq:second-test} the following two columns
are dependent over $\F(z)$.
\[
 e+zc_k,\qquad
 (C_{kl}+zM_k\ad M_l)(e+zc_l)
 =P_{kl} e+z B+z^2 \delta_l c_k,
 \quad B=C_{kl}c_l+M_k(\ad M_l)e.
\]
Write $B=\alpha e+\gamma c_k$. In the basis $e,c_k$, dependence says
\[
 0=\det\begin{pmatrix}1&P_{kl}+z\alpha\\ z&z\gamma+z^2 \delta_l\end{pmatrix}
   =z(\gamma-P_{kl})+z^2(\delta_l-\alpha).
\]
Comparing coefficients gives $\gamma=P_{kl}$ and $\alpha=\delta_l$.
This proves \eqref{eq:key} without dividing by any $\delta_k$.

\noindent\textbf{Eliminating all of $D$.}
Write $v_D=R_D b_D$. Its $k$th block is $s_k e$ since the internal
blocks are upper triangular. Write $P_D=(P_{kl})_{k,l\in D}$, so that
\begin{equation}\label{eq:s}
 s_k=x_k\big(1+(P_Ds)_k\big).
\end{equation}
The $s_k$ can be used as independent variables because
$x_k=s_k/(1+(P_Ds)_k)$ is the rational inverse. This correspondence
also works on every coordinate axis.

Put $\delta=\sum_l \delta_l s_l$. We claim that the $k$th block of
$w=R_D C_{Dj} b_j^D$ is
\begin{equation}\label{eq:w}
 w_k=s_k(c_k+\delta e).
\end{equation}
Indeed $b_j^D=e+\sum_l(\ad M_l)e\,s_l$. Substitute the proposed $w$ in
its defining system $w=X_D(C_{Dj} b_j^D+C_{DD}w)$. Before multiplication
by $x_k$, the right-hand side in block $k$ equals
\begin{align*}
 c_k+\sum_l s_l\big(M_k(\ad M_l)e+C_{kl}c_l\big)
       +\delta\sum_l P_{kl}s_l e
   &=c_k+(P_Ds)_k c_k+\delta e+\delta(P_Ds)_k e\\
   &=(1+(P_Ds)_k)(c_k+\delta e)
\end{align*}
by \eqref{eq:key}. Equation~\eqref{eq:s} and uniqueness give \eqref{eq:w}.

Let $p=P_{ij}$, $u_k=C_{ik}e$ and $U=\sum_k s_k u_k$. Then
\begin{equation}\label{eq:axes}
 b_i^D=e+U,\qquad
 C_{ij}^D b_j^D=p e+\sum_k s_k V_k+\delta U,\qquad
 V_k=C_{ij}(\ad M_k)e+C_{ik}c_k.
\end{equation}
Crucially, $e,u_k$ are independent for every $k$ since $H_{ik}\ne0$.
On the $s_k$-axis the two columns in \eqref{eq:axes} are dependent by
\eqref{eq:first-test} and the fact that $a_i^{\{k\}}$ annihilates
$b_i^{\{k\}}$. In the basis $e,u_k$ their determinant has the same form
as in the proof of \eqref{eq:key}. Writing $V_k=\alpha_k e+\gamma_k u_k$, the determinant on this axis is
\[
 s_k(\gamma_k-p)+s_k^2(\delta_k-\alpha_k)=0 .
\]
Thus $V_k=p u_k+\delta_k e$. Substituting for every $k$ proves the exact identity
\[
 C_{ij}^D b_j^D=(p+\delta)b_i^D.
\]
Testing the individual axes alone would miss products $s_k s_l$ for
$k\ne l$. Equation~\eqref{eq:w} has already collected all quadratic
terms in $\delta U$. These are precisely the products needed for the
factorization above. Left multiplication by $a_i^D$ gives $H_{ij}^D=0$. Finally
$H_{ji}^D=-H_{ij}^D$ by the coefficient of $x_ix_j$ after eliminating
$D$, since $h=0$ on the full system.
\end{proof}

\noindent\textbf{Where dimension two enters.}
A nonzero output row annihilating a nonzero input determines its line.
Each pair of columns above can therefore be tested for dependence by a
single determinant. In larger dimension annihilation by the same row need
not imply dependence.

\section{The five-variable test and three-variable shifts}\label{sec:finite}
\begin{theorem}[Local alternative]\label{thm:alternative}
Assume all input and output blocks are active. If $h\ne0$, then at least
one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Some $h_T$ with $|T|\le5$ is nonzero.
\item There are distinct $i,j$ with $H_{ij}=0$ and a set
$W\subseteq [m]\setminus\{i,j\}$ of size at most three with $H_{ij}^W\ne0$.
\end{enumerate}
The second outcome can also occur when $h=0$ (see Section~\ref{sec:limits}
with three intermediate vertices).
\end{theorem}
\begin{proof}
Suppose (i) fails. Choose $S$ inclusion-minimal with $h_S\ne0$.
By Lemma~\ref{lem:scalar} choose a pair $i,j$ and a set $W$ exposing a
nonedge in $S$, minimizing $|W|$ \emph{over all pairs in $S$}. Then
$|W|\le |S|-3$. Thus every set of vertices used in eliminating
$W$ while retaining $i,j$ lies in the proper restriction
$W\cup\{i,j\}\subsetneq S$. The scalar transfer there is identically zero.
For any smaller elimination set in $S$ all interactions between remaining
vertices keep their zero/nonzero pattern.

No $k\in W$ can be adjacent to neither endpoint. Otherwise first eliminate
$W\setminus\{k\}$. On the remaining three vertices $i,j,k$ all the
interactions are zero. The upper triangular blocks in \eqref{eq:frame}
then keep $H_{ij}$ zero on eliminating $k$, a contradiction.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,vertex/.style={draw=sea,circle,fill=white,inner sep=2pt,minimum size=17pt,font=\small},
 ed/.style={line width=.95pt,draw=sea},none/.style={dotted,draw=gray,line width=.7pt}]
\foreach \offset/\cap/\a/\b in {0/{$i$ only}/1/0,5/{$j$ only}/0/1,10/{both}/1/1}{
 \begin{scope}[shift={(\offset,0)}]
 \draw[none] (0,0)--(3.25,0);
 \ifnum\a=1 \draw[ed] (0,0)--(1.625,.68) (0,0)--(1.625,-.68);\fi
 \ifnum\b=1 \draw[ed] (3.25,0)--(1.625,.68) (3.25,0)--(1.625,-.68);\fi
 \node[vertex] at (0,0) {$i$};\node[vertex] at (3.25,0) {$j$};
 \node[vertex] at (1.625,.68) {$k$};\node[vertex] at (1.625,-.68) {$l$};
 \node[font=\sffamily\small,color=ink] at (1.625,-1.35) {\cap};
 \end{scope}}
\end{tikzpicture}

{\small\textbf{Figure 2.} The three possible types for $k,l$. The dotted
pair $ij$ is the missing edge. Vertices of the same type share a neighbor
and are therefore nonadjacent.}
\end{center}
Classify $W$ by these three adjacency types. If two vertices $k,l$ have
the same type, first eliminate $W\setminus D$ where $D=\{k,l\}$. They
remain independent because the original graph is triangle-free and smaller
eliminations preserve the pattern. Call their common neighbor $j$,
swapping endpoints if needed. The target interaction is still nonzero
after the full elimination in either orientation. To apply Lemma~\ref{lem:independent}, check its two
hypotheses separately.
\begin{itemize}
\item Eliminating $k$ or $l$ next uses $|W|-1$ vertices altogether.
By minimality the missing edge $ij$ stays absent. This is
\eqref{eq:first-test}.
\item Eliminating $j$ next also uses $|W|-1$ vertices. Now the
missing edge $kl$ stays absent by the same minimality, giving
\eqref{eq:second-test}.
\end{itemize}
The lemma shows that eliminating both $k$ and $l$ cannot expose $ij$,
a contradiction. Thus $W$ contains at most one vertex of each type,
as required.
\end{proof}

\section{Turning the alternative into an algorithm}\label{sec:algorithm}

\subsection*{Interpolation and regular points}
Use a grid of $B=32(m+2)^3$ distinct elements. The constants $0,1$
are available separately. Put $\Delta=\det(I-CX)$. The bordered determinant
\[
 P_h(x)=\det\begin{pmatrix}I-CX&b\\-aX&0\end{pmatrix}=\Delta h(x)
\]
has individual degree at most $d_i\le2$ in $x_i$ by column multilinearity.
So does $\Delta$. A restriction to five or fewer variables is zero precisely
when $P_h$ vanishes on a three-point grid in those variables. A nonzero
evaluation $y$ of $P_h$ may have $\Delta(y)=0$. On the line $\lambda y$,
$P_h$ is nonzero at $1$ and $\Delta$ at $0$, so trying distinct scalars
finds a regular witness.

For a translation on $W$, the entries of $a',b',C'$ have denominator
$\Delta_W$ and numerators of individual degree at most two by Cramer's
rule. Thus $H^W_{ij}$ has numerator of individual degree at most six over
$\Delta_W^3$. Multiplying that numerator by $\Delta_W$ gives individual
degree at most eight. A nine-point grid per variable finds a regular point
exposing any interaction that can appear. Testing $H'$ only at regular grid
points suffices.

\subsection*{Preserving earlier progress}
After finding a desired translation $y$, test $\lambda y$. Keep one
nonzero coordinate of every previously active block and all previously
nonzero directed interactions, together with the new interaction.
For the block test the code need only check that the block stays nonzero. Each old
condition has a nonzero numerator at $\lambda=0$ and the new one at
$\lambda=1$. On this line the degrees of the numerators of individual
entries are at most $d\le 2m$, those of interactions at most $3d$.
The degree of the product of these constraints, including regularity,
is bounded by
\[
 d\left(1+2m+3(m(m-1)+1)\right) < B-1.
\]
This also covers the simpler preservation tests used below. Evaluate
conditions separately. There is no need to form the product.
A nonzero value of $h$ at any regular trial ends the search.

\subsection*{All blocks active}
First test the scalar restrictions on up to five variables. If all are zero,
search for a missing interaction exposed by up to three other variables.
If none exists, Theorem~\ref{thm:alternative} certifies $h=0$. Otherwise
translate while preserving progress and repeat. A translation with zero
constant preserves the identity question by \eqref{eq:translate}.
At most $m(m-1)$ iterations can strictly increase the directed interaction
count. We use directed counts to avoid assuming skew symmetry at a new
point before the next restriction test.

\smallskip
\noindent\textbf{Algorithm 1. Search for a regular witness with all blocks active.}
\begin{enumerate}[label=\arabic*.,leftmargin=1.75em,itemsep=1pt,topsep=4pt]
\item Set the accumulated displacement $t=0$.
\item Compute the translated data at $t$ from the original transfer.
If a scalar test succeeds, find a regular witness $y$ in these coordinates
and return $t+y$.
\item For each support $W$ of size at most three, try the regular grid
points on $W$ and test all missing pairs outside $W$. If none appears,
return the identity $h=0$.
\item On the first successful line choose a regular shift $z$ preserving
activity, old interactions and a new interaction. Set $t\gets t+z$
and go back to step 2.
\end{enumerate}

\section{Removing the activity hypothesis}\label{sec:activation}
Write $h(C,a,b)$ to display the dependence on the terminal vectors.
The preceding algorithm accepts a transfer on any subset, provided its
input and output blocks are all nonzero. We use it in two further routines.
After any successful activation, update the current base point. If the
constant at a regular trial is nonzero, return that witness immediately.

\subsection*{Every input active, arbitrary output}
Let $L=\{j:a_j\ne0\}$. If $L$ is empty the answer is zero. First test
$h_L=h(C_{LL},a_L,b_L)$ by the all-active algorithm. Any witness lifts
by setting the other variables to zero. If $h_L=0$, for each $i\notin L$
and each coordinate column $e$ of block $i$ test whether
\begin{equation}\label{eq:newout}
 a_L R_L C_{Li} e
\end{equation}
is identically zero. This is a coordinate of the new output $a_i^L$.
Its input $C_{Li}e$ might have zero blocks. Choose a nonzero scalar $c$
such that
\[
 \widetilde b_L=b_L+c C_{Li}e
\]
has all blocks nonzero. Each block forbids at most one scalar. The transfer
with $\widetilde b_L$ is $c$ times \eqref{eq:newout} by linearity, and its
denominator is unchanged. This is a valid all-active call.

A nonzero answer yields a translation activating $a_i$ while retaining
all the old active input and output blocks by the line procedure. Repeat
with the larger $L$. If every test is zero, formally eliminate $L$.
The constant term is $h_L=0$ and the output on the complement vanishes,
so the full transfer is identically zero.

\subsection*{Arbitrary input and output}
Let $D=\{i:b_i\ne0\}$. If $D$ is empty the answer is zero. Test $h_D$
by the preceding routine. If it vanishes, for each $j\notin D$ and each
coordinate row $e^\mathsf{T}$ of block $j$, test
\[
 e^\mathsf{T} C_{jD}R_D b_D .
\]
This transfer has all inputs active and its output is allowed to be sparse.
It is a coordinate of $b_j^D$. A witness activates the new input block by
a translation preserving the old inputs. The verified program also
preserves the old nonzero outputs in this step. If all tests vanish,
eliminating $D$ leaves zero constant and zero input on the complement.

\subsection*{Implementing a restriction}
The Lean program factors every coefficient through two coordinates, padding
unused columns of $U_i$ and rows of $V_i$ with zeros. A Boolean mask
selects the blocks. In an all-active call we disconnect each excluded
block by zeroing its block row and column of $C$ and giving it
$b_i=e_1$, $a_i=e_2^\mathsf{T}$. That block is active and contributes
$x_i e_2^\mathsf{T} e_1=0$. We discard its coordinate on return.
A useful early exit on a retained set $S$ tests $a_i b_i=0$ and
$a_i C_{ij}=0$ for all $i,j\in S$. The first conditions kill the
linear term and the second give $a_S X_S C_{SS}=0$, killing all
higher terms. Both tests just scan the indicated blocks.

\subsection*{Termination}
Each routine enlarges its own active set at most $m$ times. A call in a
lower routine is made with its own local copy of the data, and only its
returned witness is used by the caller. In particular, zero answers on
the perturbed inputs in \eqref{eq:newout} do not change the caller's
current base point. These two nested reductions have fixed depth.
Together with Section~\ref{sec:reduction} this proves correctness.

\section{Complexity and fields}\label{sec:complexity}
\subsection*{Unit-cost model}
A scalar operation in $\F$ costs one instruction, as does a zero test.
An index operation, comparison, branch or access to one array cell also
costs one instruction. A cell contains a scalar, an index or a handle.
We represent a set of blocks by a Boolean mask. Membership reads
one cell and building the mask inspects each candidate. We use no
operation that compares entire arrays or encodes a collection of entries
in one integer. The input consists of the $m+1$ dense sheets of
\eqref{eq:pencil} and, when supplied, the grid of Section~\ref{sec:algorithm}.
Copying them takes $O((m+1)np+B)$ instructions.

\paragraph{Dense subroutines.}
For dimensions at most $s$, a dot product uses at most $s$
multiplications and $s$ additions, with a bounded number of accesses
and index operations per term. A product computes at most $s^2$ dots.
At each pivot, scan at most $s^2$ cells for a nonzero residual,
record its row and column and apply a rank-one update to each of a
constant number of tables. Each cell needs only a bounded number
of old entries and arithmetic operations. There are at most $s$
pivots and one unsuccessful scan. This proves an $O((s+1)^3)$ bound
for either product or elimination, including the padded inverse.
The same order covers a translation on $s$ blocks.

\paragraph{Active search.}
For these cost estimates put $M=m+1$. The verified program tests regularity directly on the
first 42 grid values. A local test involves at most five blocks, hence
dimension $d\le10$. On a line a scalar numerator times its denominator
has degree at most $2d$, and an interaction numerator times the regularity
determinant has degree at most $4d$. Even excluding zero costs just one
more value. Successive coordinate choices therefore need at most
$4d+2\le42$ distinct values. The individual degree bounds in
Section~\ref{sec:algorithm} also justify this choice.

Scan padded tuples of five block--value pairs, or two endpoints and
three such pairs. Both scans have length $O(M^5)$. Each tuple uses
bounded work by restricting to its support and the endpoints.
Once an interaction is found, try at most $B=O(M^3)$ line parameters.
For each, test the old terminals and all ordered pairs in $O(M^2)$
work, using only the changed blocks and the endpoints of each test.
This includes endpoints touched by the shift. Rebuilding the center
costs $O(M^3)$ per round. At most $m(m-1)+1$ rounds cost $O(M^7)$.

\paragraph{Activation and rank.}
With lower-level cost $T$, a round tries at most $2m$ terminal
coordinates and one direct call. At each coordinate, choosing a legal
probe costs $O(M^4)$ by a grid scan. One lower-level call and a line
scan of $B$ full translations cost $O(T+M^6)$. At most $M$ rounds
give $O(M^2(T+M^6))$. The two levels thus cost $O(M^9)$ and
$O(M^{11})$, respectively. The rank search uses at most
$np(1+\min(n,p))$ calls. Factoring all coefficients, rebuilding the
shared matrices on each pass and testing at most $3m$ changes of point
take $O(N^4)$ more. This gives $O(\mathcal W)$, hence $O(n^{14})$ for
square pencils with $m=O(n)$ and $O(n^{25})$ for $m=O(n^2)$.

\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
Computation & Repetitions & Total cost\\
\midrule
Active search & $\le m(m-1)+1$ rounds & $O(M^7)$\\
Output activation & $\le M$ rounds & $O(M^9)$\\
Input activation & $\le M$ rounds & $O(M^{11})$\\
Testing residual entries & $\le np(1+\min(n,p))$ calls &
  $O(np(1+\min(n,p))M^{11})$\\
Shared tables and final point & $O(N)$ dense solves & $O(N^4)$\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{Why the intermediate sizes stay polynomial}\label{sec:height}
A direct bound on one update can lose a factor polynomial in $N$.
Repeating such a bound at every pivot or change of center would give
no useful estimate. We use two invariants. Each pivot is described by
a minor of the matrix at the start of its elimination. Each center is
described by the sum of the displacements accepted since the start of
its own call.

For $a/b\in\Q$ in lowest terms, $b>0$, define its height as the least
$H$ with $|a|,b\le2^H$. For a fraction in $\F(u)$, use the least
common upper bound on the degrees of a polynomial numerator and
a nonzero polynomial denominator representing it. In both cases
an operation on heights $H,K$ gives height at most $H+K+1$.
A dot product of length $s$ therefore costs at most $1+s(H+K+2)$
in height, including partial sums. For a determinant of order $s$ with
entry heights at most $H$, the bound
\[
                     8(s+1)^4(H+1)
\]
suffices. Clear denominators separately in each column. In the rational
case each resulting integer has magnitude at most $2^{sH}$ and there
are at most $s!$ products in the determinant. In the polynomial case
each entry has degree at most $sH$ and addition preserves the maximum
degree bound. Dividing by the product of the column denominators gives
the assertion in both cases.

\paragraph{Elimination and translation.}
For a matrix $M$, let $G$ denote the inverse of its current pivot
submatrix, extended by zeros. The other three tables are $I-MG$, $I-GM$ and $M-MGM$.
The entries of $G$ are ratios of minors of $M$. The preceding estimates
give $64(s+1)^6(H+1)$ for all four tables when the dimensions are
at most $s$. The temporary values in a pivot update, including division by
the pivot, fit $512(s+1)^6(H+1)$. Substitution in \eqref{eq:translate}
gives $10^8 N^{10}(H+1)$ for a translation on at most $m$ blocks when
the old data and displacement have heights at most $H$.

\paragraph{Position versus temporary storage.}
Let $H_0$ bound the input heights and $L$ the grid heights. Bound the
returned displacements of the active solver and the two activation
layers, in order, by
\[
 Y_0=1+((N-1)^2+1)(2L+3),\qquad
 Y_{i+1}=1+N(L+Y_i+2)\quad (i=0,1).
\]
The first solver adds at most $(N-1)^2+1$ vectors formed from grid
values and line parameters. Each activation layer adds at most $N$
scaled answers from the preceding level. The rank loop adds at most
$N-1$ displacements of height $Y_2$. All the other tables are rebuilt.
In particular, the temporary height of a failed line test never becomes
the input height of a later round.

More precisely, write $H$ for the height supplied to one scalar
search. With the corresponding $Y_i$ above, the three peak bounds are
\[
 \begin{array}{ll}
 \text{All terminals active} &10^{26}N^{10}(H+Y_0+1),\\
 \text{Every input active}   &10^{36}N^{20}(H+Y_1+1),\\
 \text{General terminals}    &10^{46}N^{30}(H+Y_2+1).
 \end{array}
\]
The first uses one dense translation and solves on at most five blocks.
Each additional layer passes the translated system, possibly with a
perturbed input, down one level. Its own line search needs a second
translation, whose result stays local. The rank pass contributes one
more factor of $N^{10}$ for evaluation, elimination and shared products.
Expanding these fixed layers in \leanfile{Peak} gives the common bound
\begin{equation}\label{eq:height}
 10^{54}N^{40}(H_0+Y_2+L+1)
       \ \le\ 10^{60}N^{44}(H_0+L+1).
\end{equation}

\subsection*{Rational inputs}
Use the grid $0,1,\ldots,B-1$. Let $\ell$ be the maximum binary length
of a reduced input fraction, counting one bit for the sign and one
digit for zero. Take $\ell=0$ on an empty array. Put
\[
          d_*=10^{64}N^{47},\qquad D=(\ell+1)d_* .
\]
Since $B\le256N^3$, substituting $H_0=\ell$ and $L=B$ in
\eqref{eq:height} bounds the height of every stored rational by $D$.
Its binary length is at most $2D+3$.

For each gate, form the ordinary cross products, normalize
the sign and divide numerator and denominator by their positive gcd.
Each product has magnitude at most $2^{2D}$, the unreduced numerator
at most $2^{2D+1}$. The Euclidean algorithm starts with the absolute
raw denominator as divisor. In two divisions the positive divisor at
least halves, giving at most $4D+1$ Euclidean rounds per gate. Dividends,
divisors, quotients, products of quotient and divisor, and remainders
are all bounded by $2^{2D+1}$. These estimates concern the arithmetic
on the executed path. Ordinary binary multiplication and long division
now give polynomial bit cost per gate.

\subsection*{An arbitrary field without a grid}
Introduce one indeterminate $u$ and use $1,u,\ldots,u^{B-1}$. Extension
preserves symbolic rank since it preserves the vanishing of each minor.
The entries of $\F$ have height zero in $\F(u)$. With $H_0=1$ and
$L=B$, \eqref{eq:height} gives height at most $d_*$ throughout.
Store each fraction as two coefficient arrays of length $d_*+1$.
A zero test scans the numerator. A gate uses convolution to form
$P/Q$ with $\deg P,\deg Q\le2d_*$ and $Q\ne0$. To restore the storage
bound solve the homogeneous linear system
\[
             RQ-SP=0,\qquad \deg R,\deg S\le d_* .
\]
The height bound supplies a nonzero solution among $2d_*+2$
unknowns and $3d_*+1$ equations. Any such solution has $S\ne0$,
since $S=0$ forces $R=0$. Elimination and a free column therefore
recover a short representation $R/S$ using $O((d_*+1)^3)$ instructions
over $\F$. Including initialization, the cost is
$O(\mathcal W N^{141})$. This conservative simulation avoids any
assumption on the number or enumeration of base-field elements.

\paragraph{The final point.}
At a maximizing point some minor of order $r_*$ is nonzero.
Its degree in $x_i$ is at most two. By multilinearity, a term taking
three or more columns from $A_i$ vanishes by dependence. Replace one coordinate
at a time by one of three distinct values, testing the rank after each
trial. One trial keeps this minor nonzero. The program may accept
any trial maintaining rank, so the minor used to justify the next
step may change. A last elimination returns its indices. We return
these indices, the rank and one of three labels per variable.

Over an explicit finite field with efficient arithmetic, one also gets
polynomial bit time. Using $\F_4(u)$ over $\F_2$ permits a final point
in $\F_4^m$. A prescribed triple works as in Corollary~\ref{cor:completion}.

\paragraph{Bit-time interpretation.}
Indices are positions, counts, strides and fixed powers of dimensions.
Loops carry masks, indices and addresses. Array lengths and loop bounds
are polynomial in $N$, so indices use $O(\log(N+2))$ bits. Even scanning
the records at each access takes polynomial time on a Turing machine.
If $np>0$, the dense input length dominates $N$ up to a constant.
For $np=0$ return rank zero and empty index lists immediately, counting
the $m$ output labels in the length if requested.
This proves Theorem~\ref{thm:main}.\hfill$\square$

\section{Two extensions}\label{sec:extensions}
\subsection{Binary weights on rank-one updates}
For context on weights on minors see \cite{hirai}. Weighted linear
delta-matroid intersection \cite{matoya} provides a related algorithm
for alternating data. Here only the rank-one variables receive weights.
Allow any number of independently weighted rank-one terms alongside an
arbitrary rank-two pencil $B(x)$ as in Theorem~\ref{thm:main}. Put
\[
 A(x,y)=B(x)+U\diag(y_1,\ldots,y_t)V,
\]
where the $y$ variables are distinct and disjoint from $x$. Give $x$
weight zero. Fix an order $0\le k\le\min(n,p)$ and allow row scores $\rho_i$, column scores
$\gamma_j$, and variable weights $w_s$, all signed binary integers.

\begin{corollary}\label{cor:weights}
One can deterministically maximize
$\rho(I)+\gamma(J)+w(S)$ over $|I|=|J|=k$ and
$[y^S]\det A[I,J]\ne0$ as a polynomial in $x$. A maximizing triple
and an evaluation of $x$ witnessing its coefficient can be found in
polynomial time, or infeasibility certified.
\end{corollary}
\begin{proof}
By determinant expansion the coefficient, up to sign, is
\begin{equation}\label{eq:mix}
 \det\begin{pmatrix} B[I,J]&U[I,S]\\V[S,J]&0\end{pmatrix}.
\end{equation}
For example, take the Schur complement of $\diag(y_s^{-1})$ in a matrix
bordered by $U,-V$ and expand its diagonal. Construct the column matroid
over $\F(x)$ of
\[
 \left[\, I_{n+t}\ \middle|\ 
 \begin{matrix}B(x)&U\\V&0_{t\times t}\end{matrix}\,\right].
\]
Intersect it with the partition matroid having the following quotas.
\begin{center}
\begin{tabular}{@{}p{.58\linewidth}cc@{}}
\toprule
Part & Quota & Column weight\\
\midrule
First $n$ identity columns & $n-k$ & $-\rho_i$\\
First $p$ columns of the right block & $k$ & $\gamma_j$\\
Each remaining identity column paired with its corresponding right-block column
& $1$ & $0,\ w_s$\\
\bottomrule
\end{tabular}
\end{center}
Seek a common independent set of size $n+t$, so every quota is tight.
Let $I$ be the original rows whose identity columns were omitted, $J$ the
original columns chosen, and $S$ the pairs choosing the right-hand option.
Expanding on the selected unit columns gives \eqref{eq:mix}. The objective
differs by the fixed constant $-\rho([n])$. Each independence query restricts
columns of a rank-two pencil and is answered by Theorem~\ref{thm:main}.
Apply weighted matroid intersection \cite[\S41.3]{schrijver}, then Theorem~\ref{thm:main}
to the final coefficient.
\end{proof}
For a homogeneous $B$, one may assign all its variables a common weight
$c$ by adding $ck$ and replacing $w_s$ by $w_s-c$, since the coefficient
in \eqref{eq:mix} has $x$-degree $k-|S|$ when nonzero.

\subsection{Independent nonlinear responses of size two}
Let $S_i(y_i)$ be rational $2\times2$ matrices in pairwise disjoint groups
of variables. Work over a common field large enough for sampling,
passing to an extension if necessary. This preserves the symbolic rank.
Assume we can compute in polynomial time regular samples whose vectors
\[
 \pi(S)=(1,S,\det S)\in\F\oplus\F^{2\times2}\oplus\F
\]
span the coefficient space of $\pi(S_i)$ after clearing denominators.
For a fixed number of variables per group and polynomial degree bounds
on numerators and denominators, evaluate on a sufficiently large grid,
discarding poles. Indeed, a linear functional vanishing on all regular
samples gives a polynomial after clearing denominators. Multiplying
by the common denominator once more makes it vanish on the entire
grid, so interpolation proves the required identity.

\begin{corollary}\label{cor:ports}
For $A=B(x)+\sum_i U_i S_i(y_i)V_i$, with $B$ as above and independent
of every $y_i$, the commutative rank reduces in polynomial time to
Theorem~\ref{thm:main}, given such sampling procedures.
\end{corollary}
\begin{proof}
Each minor of $A$ is separately linear in each vector $\pi(S_i)$ by the
minor expansion of a rank-two update. Clearing denominators and using
disjoint variable groups shows that vanishing depends only on their
respective spans $W_i$. We give a replacement for one group, writing $W$.

If $\det(Q-P)=0$ for all sampled pairs, fix a sample $P$ and let $L$ be
the linear span of the differences $Q-P$. Each difference is singular,
and pairwise differences are singular. Polarizing the determinant shows
that $\det$ vanishes on $L$. Thus $P+Z$ with $Z$ a generic linear
combination of a basis of $L$ gives the same span. Each basis
direction has rank at most one, as does its image under multiplication
by $U_i,V_i$ on the left and right.

Otherwise take $P,Q$ with $K=(Q-P)^{-1}$ defined. Let $D(X,P)$ be the
polar form $\det(X+P)-\det X-\det P$, and set
\[
 T_P(a,X,b)=(a,X+aP,b+D(X,P)+a\det P),\qquad
 J(a,X,b)=(b,\ad X,a).
\]
The maps are linear and invertible, preserving $ab-\det X$.
The composition $T=T_P J T_K J$ sends $(1,0,0),(0,0,1)$ to
$\pi(P),\det K\,\pi(Q)$. Hence
$T^{-1}W=\F\oplus L\oplus\F$ for some matrix space $L$.
The determinant cannot vanish identically on $L$. Otherwise the outer
coordinates of $T^{-1}\pi(S_i)$ have product zero in the rational
function field. One coordinate is then identically zero, contradicting
the two sampled points. For a generic linear combination $Z$ of a basis of
$L$, $\pi(Z)$ thus spans this entire space by its constant, linear and
quadratic terms. The identity
\[
 T\pi(Z)=\det(I+KZ)\,\pi\big(P+Z(I+KZ)^{-1}\big)
\]
follows by inversion or polynomial expansion. For an external matrix $E$,
implement the replacement by
\[
 \begin{pmatrix}E+UPV&UZ\\-V&I+KZ\end{pmatrix}.
\]
The lower-right block is generically invertible. Its Schur complement
is the desired replacement and its rank contribution is two. Each new
variable occurs in only two columns. Applying this construction separately
for each group and subtracting the known auxiliary ranks proves the result.
\end{proof}

\section{Limits of the local argument}\label{sec:limits}
\subsection*{A nonzero scalar may require every variable}
For $m\ge2$ order the first and second coordinates separately and use
$b_i=e_1,\ a_i=e_2^{\mathsf T}$. Let $E_{ij}$ denote a matrix unit and set
\[
 C=\begin{pmatrix}P&Q\\H&P\T\end{pmatrix},\quad
 P=\sum_{k=2}^{m-1}E_{k,k+1},\quad Q=E_{mm},\quad H=E_{12}-E_{21}.
\]
In $v=(s,y)$ we have $s_1=x_1$, $y_2=-x_1x_2$ and
$y_k=x_k y_{k-1}$ for $k\ge3$. The identity used in
Lemma~\ref{lem:triple} gives $h=-y_m^2=-(x_1\cdots x_m)^2$.
Every proper restriction vanishes. This example needs the graph step in
Theorem~\ref{thm:alternative} when $m>5$.

\subsection*{Why the scalar support is minimized first}
Take $r\ge3$ intermediate vertices and two more vertices $i,j$. Again
$b_k=e_1$, $a_k=e_2^{\mathsf T}$. With $T=[r]$, set
\[
 C_{TT}=\begin{pmatrix}P&Q\\H&P\T\end{pmatrix},\quad
 P=E_{31}+\sum_{k=4}^r E_{k,k-1},\quad Q=E_{12}-E_{21},
\]
where $H$ is alternating with upper entries one. Set $C_{ik}=\alpha_k E_{21}$
and $C_{jk}=g_k E_{21}$ using $2\times2$ matrix units, $\alpha=\mathbf1$,
$g=\mathbf1+e_r$. Use adjugates in reverse and zero blocks between the two
endpoints and on their diagonals. The scalar transfer is zero by the
summation identity of Lemma~\ref{lem:triple}, since all pairs obey
\eqref{eq:adj}, including the nonedge.

Let $D=\diag(x_1,\ldots,x_r)$, $A=(D^{-1}-P)^{-1}$ and
$B=AQA\T$. The upper-right block of $R_T$ is $(I-BH)^{-1}B$ by block
elimination. Writing $B=u v\T-v u\T$ with $u=Ae_1,\ v=Ae_2$ shows
$BHB=(v\T H u) B$. The translated $C_{ij}^T$ is a multiple of
$E_{21}$ because the two exterior blocks are multiples of $E_{21}$.
The translation changes only the first component of the row $a_i$
and the second component of the column $b_j$. Hence
\[
 H_{ij}^{T}=-\alpha\T(I-BH)^{-1}B g
 =\frac{x_1x_2\cdots x_r}{1-v\T H u}.
\]
Here $v=x_2 e_2$ and $u_r=x_1x_3\cdots x_r$. This particular interaction
first appears with all $r$ intermediate vertices. Its denominator is a
unit at the origin. This proves that no uniform bound can hold for a prescribed missing interaction.

\subsection*{Dimension three defeats the same local alternative}
Take the direct sum at each vertex of a two-dimensional zero transfer
with complete graph ($P=Q=K=0$ and $H$ alternating with upper entries one)
and a one-dimensional directed path with input at vertex $1$, output at
$m$ and transitions $k\to k+1$ of value one. Share the variable at each
vertex. For $m>5$ all blocks are active, $h=x_1\cdots x_m$, and the
initial interaction graph is complete. Neither outcome of
Theorem~\ref{thm:alternative} holds. This example rules out this particular test. It gives no general lower bound.

\section{Formal verification of the algorithm}\label{sec:formal}
The main theorem is \texttt{SymbolicRank.edmonds\_rank\_two}
in \leanfile{Edmonds}. Its conclusion has the following form.
\begin{center}
\begin{minipage}{.89\linewidth}
\ttfamily\small
\textcolor{sea}{theorem} edmonds\_rank\_two\\
\hspace*{1em}$\colon$ $\exists$ c $\colon$ Indexed.Controllers, c = Indexed.algorithms $\land$\\
\hspace*{3.5em}Indexed.Specification c
\end{minipage}
\end{center}
The tuple in \leanfile{RPrograms} contains three executable commands.
Each is fixed before the dimensions, scalar field or input entries
are given. The specification quantifies over all $m,n,p$, including
zero, and all matrices satisfying the rank promise. The routines take
no pivot, factorization, oracle for the scalar problem or a priori
input bit bound. A supplied grid must have pairwise distinct elements.
These input conditions are promises.

\subsection*{Inputs, outputs and guarantees}
The initial array stores $A_0,A_1,\ldots,A_m$ by rows and then the
grid, if supplied. The output is an integer $r$ and three arrays.
The first two list $r$ row and $r$ column indices. The third gives
one label in $\{0,1,2\}$ per variable. With $I,J$ the listed indices
and $t$ the decoded point, the proof establishes
\[
       \rk_{\F(x)}A(x)=r,\qquad \rk A(t)=r,\qquad
       \det A(t)[I,J]\ne0 .
\]
A minor witnesses the lower bound. The implication from a failed
search to vanishing of all residual entries gives the upper bound.
The code writes each index separately.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Command & Input field & Label values & Event bound $U$\\
\midrule
\texttt{withGrid} & Any, with grid $g$ & $g_0,g_1,g_2$ & $10^{29}\mathcal W$\\
\texttt{overQ} & $\Q$ & $0,1,2$ & $10^{29}\mathcal W$\\
\texttt{anyField} & Any, no grid & $1,u,u^2$ & $10^{230}\mathcal W N^{141}$\\
\bottomrule
\end{tabular}
\end{center}

\subsection*{How the count is tied to the answer}
A command in \leanfile{RCore} is a finite tree of returns, arithmetic
gates, tests, sequencing, branches, bounded loops and calls to fixed
subcommands. Index literals are below 128. An expression can project one component, do elementary
arithmetic or a comparison on indices, construct a pair of handles,
read one array cell, or append one cell. It cannot invoke a host
function. Arrays are indexed buffers. A checked
read past the length returns a reference to the scalar constant zero.
This implements implicit zero vectors and the tails of constant polynomials. Reads of field elements
are checked separately and must always be valid. Each array handle
carries a logical length. An append writes one new cell and advances
that length. The long arrays grow along a single sequence of appends,
so no step needs to copy a prefix.

The interpreter in \leanfile{RCostExec} computes the output, final
scalar array and time together. For instance, if two operand
expressions take $u,v$ instructions, a gate uses $10+u+v$,
including the scalar reads, arithmetic and append. A test uses $7+u$.
Each branch charges its condition and the selected arm. No constructor
accepts a user-supplied running time. Height measurements and validity
assertions are used in the proof alone.

\subsection*{Why two descriptions of the computation are useful}
The algebraic proofs are simplest when a matrix is a typed family of
addresses and every arithmetic result has a new address. The type
\texttt{Job} in \leanfile{UCore} implements this convention. It records
arithmetic gates, zero tests and explicit visits. The inductive relation
\texttt{Stops} in \leanfile{UTermination} witnesses a finite execution.
It has no rule for division by zero or an invalid scalar read. Each
gate adds one scalar cell. Thus a run with $g$ gates ends with exactly
$g$ more scalar cells than it started with.

There is a potential accounting issue here. A function from index pairs
to addresses could hide an arbitrarily long computation. The proof
therefore constructs a first-order command for each procedure. A row of
a matrix, for example, is a base offset and an array handle. Reading
its $j$th entry computes the offset and accesses just that cell.
An entire new row must be tabulated by a loop if it is to be stored.

Forgetting the index charges of a command gives a job. The relation
\texttt{Same} in \leanfile{RReal} matches this job to the typed one
gate by gate, including the operands and continuations for each test
outcome. A visit remains for each loop iteration, including one that
exits early. If there are $g$ gates, $z$ tests and $v$ visits, put
$E=6g+4z+4v$. For a fixed command $c$,
\leanfile{RCost} proves that the same execution has instruction count
$T$ satisfying
\[
                 E\le T\le K_c(E+1),\qquad K_c=\texttt{c.factor}.
\]
Indeed, each expression has a fixed maximum cost. Sequencing adds the
two allowances, branching adds the test and the larger allowance,
and each loop visit pays for a body execution. Induction over the syntax
and the remaining loop count proves the inequality. The event bounds for the three commands give $E\le U$. The factor $K_c$ is independent of the
dimensions, field, data and input bit lengths.

\subsection*{From the local lemma to the main theorem}
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}Xll@{}}
\toprule
Proof obligation & Typed computation & First-order code\\
\midrule
Pivots and rank-one updates & \leanfile{UElim} & \leanfile{RElim}\\
Factorization & \leanfile{UFactor} & \leanfile{RFactor}\\
Shared matrices & \leanfile{UFacEntry} & \leanfile{RFacEntry}\\
Active search & \leanfile{UTinySolve} & \leanfile{RTinyJob}\\
Two levels of activation & \leanfile{UScalar} & \leanfile{RScalar}\\
Rank increases & \leanfile{URank} & \leanfile{RRank}\\
Three-value point and final minor & \leanfile{UShort} & \leanfile{RShort}\\
Base-field simulation & \leanfile{USim} & \leanfile{RSim}\\
All three calling conventions & \leanfile{UEntry} & \leanfile{REntry}\\
\bottomrule
\end{tabularx}
\end{center}
In \leanfile{RProof}, \texttt{Finishes} combines the valid finite
execution, instruction bound and result. For the rational command,
\texttt{SmallRationals} covers the same path and the final scalar
array, including the normalization bounds in \leanfile{UGcd}.
The compiled examples in \leanfile{UseTheorem} recover the exponents
$14,155,25$ from the main theorem. The toolchain and manifest in
\texttt{lean/} pin Lean~4.28.0 and mathlib v4.28.0. After fetching
the mathlib cache as described in the project's README, run \href{https://github.com/tomabou/math/blob/c3d168765d78454c491ab5cd581886c3f1e038ca/edmonds-2r/lean/recheck.sh}{\texttt{bash lean/recheck.sh}}
from the project root to replay the proofs, print the axiom dependencies of
\texttt{SymbolicRank.edmonds\_rank\_two} and run the execution checks.

The kernel proof uses only propositional extensionality, classical
choice and quotient soundness. The claims about Turing machines,
the Python implementation and Section~\ref{sec:extensions} are outside
the Lean theorem. The abstract model leaves memory layout, compiler
behavior and host runtime unspecified.

\section{Implementation and reproducibility}\label{sec:code}
The paper, Lean proofs, Python code and test cases are in the companion project.
\begin{center}
\url{https://github.com/tomabou/math/tree/main/edmonds-2r}
\end{center}
The program \href{https://github.com/tomabou/math/blob/c3d168765d78454c491ab5cd581886c3f1e038ca/edmonds-2r/rank2.py}{\texttt{rank2.py}}
uses rational arithmetic from the Python standard library or
\texttt{python-flint}. For finite fields it accepts prime-field inputs
and constructs a sufficiently large extension deterministically.
The output gives a rank, row and column indices, and a specialization.
Evaluating the indicated minor checks the lower bound. The upper
bound follows from the stopping criterion proved in
Sections~\ref{sec:algorithm} and~\ref{sec:activation}.

\subsection*{Reproducing the examples}
From the project root, use Python 3.10 or later.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Input & Command\\
\midrule
Alternating triangle & \texttt{python rank2.py -{}-stdlib triangle.json}\\
Seven variables & \texttt{python rank2.py -{}-stdlib -{}-no-shortcuts chain7.json}\\
Characteristic two & \texttt{python rank2.py extension.json}\\
\bottomrule
\end{tabular}
\end{center}
The first example has rank two. The last requires \texttt{python-flint}.
Its determinant is $x(x+1)$ and an extension point witnesses rank two.

In the seven-variable example, Figure~1 moves $x_2,x_3$ to illustrate
the risk of losing an edge. The program tries supports in index order
and moves $x_1,x_2$ first. Both paths take two moves at rank 14 and
reach rank 15 at the all-ones point. The command
\href{https://github.com/tomabou/math/blob/c3d168765d78454c491ab5cd581886c3f1e038ca/edmonds-2r/scripts/check_walkthrough.py}{\mbox{\texttt{python scripts/check\_walkthrough.py}}}
uses SymPy~1.14.0 to verify the determinant and both sets of interactions
symbolically from \texttt{chain7.json}.

\subsection*{Checks by expansion}
With \texttt{python-flint} 0.9.0, the command
\texttt{python verify.py -{}-full} runs the checks below.
The same 400 integer instances are used in each characteristic.
They have at most five rows, five columns and four variables.
The test driver expands minors by permutations to find the target
rank, then independently verifies the returned minor at the given point.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Characteristic & Expanded instances & Augmentations & Structured transfers\\
\midrule
$0$   &400&144&12\\
$2$   &400&184&12\\
$3$   &400&153&12\\
$5$   &400&144&12\\
$101$ &400&144&12\\
\bottomrule
\end{tabular}
\end{center}
An augmentation is one successful rank pass, even if the gain exceeds one.
The last column counts four sizes each of the squared-product example,
a path, and a cancellation between opposite orders. Further checks cover
sparse outputs and delayed edge creation. The seed $20261226$ is used
only for test data. The rank algorithm makes no random choices.

\paragraph{Preparation of the manuscript.}
OpenAI Codex assisted with the exposition, reference checks, figures,
Python changes and tests, and development of the Lean programs and
proofs of correctness, instruction bounds and rational size bounds.
In this revision OpenAI Codex helped compare the related algorithms
and align the description of formal verification with the Lean specification.

\phantomsection
\pdfbookmark[1]{References}{refs}
\end{document}